\documentclass[11pt,letterpaper]{article}
\usepackage[textwidth=6.15in,textheight=8.65in,centering,headheight=14pt,headsep=17pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{linkblue}{RGB}{22,73,102}
\usepackage[colorlinks,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={The Strong Mazur Conjecture and Covering Exponents on Abelian Varieties},
  pdfauthor={Ma Yicen},pdfsubject={Diophantine approximation and periods}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{hypothesis}{Hypothesis}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\newcommand{\M}{\mathcal M}
\newcommand{\Aq}{\overline{\mathbb Q}}
\newcommand{\hh}{\widehat h}
\newcommand{\tr}{\mathsf t}
\newcommand{\zar}[1]{\overline{#1}^{\,\mathrm{Zar}}}
\newcommand{\cl}[1]{\overline{#1}^{\,\mathrm{an}}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\eps}{\varepsilon}
\newcommand{\dR}{\mathrm{dR}}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\trdeg}{trdeg}
\newcommand{\source}[3]{\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/#1.lean\#L#2}{\texttt{#3}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\vspace{-2.1em}\Large\bfseries The Strong Mazur Conjecture and\\[3pt] Covering Exponents on Abelian Varieties}
\author{Ma Yicen}
\date{\small December 27, 2026}
\begin{document}
\maketitle
\begin{abstract}
We reduce the strong form of Mazur's conjecture for abelian varieties to a stability property of polynomial relations among length-one path integrals on affine curves. The reduction uses a single curve through two prescribed points and the Kummer theorem for a point with Zariski-dense orbit. Under this stability hypothesis, normalized real logarithms of such a point are algebraically independent over the field of pure first periods. Assuming in addition a subspace theorem with curve-period coefficients, we compute the uniform covering exponent of every Zariski-dense subgroup of rational points. It is half the minimum, over positive-dimensional abelian quotients, of the rank of the projected subgroup divided by the dimension of the quotient. For a simple variety this gives Waldschmidt's conjectured exponent. Under the same two hypotheses we obtain a box discrepancy bound in the simple case. We give unconditional examples of the qualitative result in every dimension.
\end{abstract}

\section{Introduction}

Let $K$ be a number field with a fixed embedding into $\R$, and let $A/K$ be an abelian variety of dimension $g>0$. We write $A(\R)^0$ for the identity component and say that $A$ is simple if it is simple over $K$. For a subgroup $\Gamma\subset A(K)$, let $\cl{\Gamma}$ denote its closure in $A(\R)$ and let $\zar{\Gamma}$ be its geometric Zariski closure. The latter descends to $K$.

The strong form of Mazur's conjecture asks whether the multiples of \emph{each} non-torsion point on a simple abelian variety are dense in the identity component after passage to a suitable multiple. This formulation appears in Waldschmidt \cite[p.~37]{Wal} and, for $K=\Q$, in Prasad \cite[Section~8, Conjecture~3]{Pra}. Prasad's earlier subgroup conjecture \cite[Conjecture~1]{PraEarly} asks for the identity component of the real closure to come from an abelian subvariety. For a circle, an infinite orbit suffices. Already in a two-dimensional torus, an infinite orbit can lie on a circle.

We isolate two external statements. Hypothesis~\ref{hypC} concerns polynomial relations on a curve. Hypothesis~\ref{hypS} is a subspace theorem. Appendix~\ref{app} specifies their relation to declarations in the public Lean sources of \cite{OA}. We state the implications explicitly so that the arithmetic argument can be checked independently of those sources.

\begin{theorem}[Real closure]\label{density}
Assume Hypothesis~\ref{hypC}. For every subgroup $\Gamma\subset A(K)$, put $B=(\zar{\Gamma})^0$. Then
\[
  (\cl{\Gamma})^0=B(\R)^0,\qquad \cl{\Gamma}=\Gamma+B(\R)^0.
\]
In particular, if $A$ is simple and $P\in A(K)$ has infinite order, then
$\cl{\Z P}\supseteq A(\R)^0$.
\end{theorem}

Fix a symmetric ample line bundle on $A$ and its canonical height $\hh$. Fix a translation-invariant metric on $A(\R)$ inducing a flat Riemannian distance on each component. For a Zariski-dense subgroup $\Gamma$ define
\begin{align}
 \eta_\Gamma(H)&=\sup_{x\in A(\R)^0}
        \min_{\gamma\in\Gamma,\ \hh(\gamma)\le H}\dist(x,\gamma),\label{eta}\\
 \rho_\Gamma&=\min_{D\subsetneq A}
       \frac{\rank\pi_D(\Gamma)}{\dim(A/D)},\qquad \pi_D:A\longrightarrow A/D .
       \label{rho}
\end{align}
Here $D$ runs over proper abelian subvarieties defined over $K$, including zero. All the ratios are positive, and only finitely many values can occur.

\begin{theorem}[Covering exponent]\label{cover}
Assume Hypotheses~\ref{hypC} and~\ref{hypS}. For every Zariski-dense $\Gamma\subset A(K)$,
\[
             \eta_\Gamma(H)=H^{-\rho_\Gamma/2+o(1)}
             \qquad (H\longrightarrow\infty).
\]
If $A$ is simple and $\Gamma$ has positive rank $r$, the exponent is $r/(2g)$.
\end{theorem}

The case $\Gamma=A(K)$ of positive rank on a simple variety gives the prediction of \cite[Conjecture~1.1]{Wal}. Fishman, Lambert, Merrill and Simmons \cite[Theorem~1.5]{FLMS} relate this prediction to very well approximable matrices. We work with the dual matrix and retain the linear constraints on its entries imposed by the point tuple. These constraints determine which quotient limits the rate. For instance, for a product of two non-isogenous elliptic curves with a product subgroup of ranks $1$ and $3$, the first projection forces exponent $1/2$, whereas counting in the product alone gives the weaker obstruction $1$.

The proof has two parts. In Sections~\ref{secpaths}--\ref{sectop}, we transfer the Galois action on paths to translations by specified integral periods. For density, the only relation to test is a determinant. For approximation, we use the resulting algebraic independence to compute ranks on rational subspaces in Section~\ref{secmat}. Section~\ref{secapprox} proves Theorem~\ref{cover}. Section~\ref{secextra} treats discrepancy and fixed targets. Section~\ref{secclassical} gives classical criteria and examples independent of both hypotheses.

\section{The path comparison on an affine curve}\label{secpaths}

Let $F\subset\C$ be a number field dense in $\C$. Let $U/F$ be a smooth geometrically connected affine curve admitting a finite \'etale map to an open subscheme of $\mathbb A^1_F$. Fix distinct $x,y\in U(F)$. Choose a path $\delta$ from $x$ to $y$ and free generators $\beta_1,\ldots,\beta_d$ of $\pi_1(U(\C),x)$. Their classes form a basis of $H_1(U(\C),\Z)$. Choose regular differentials $\eta_i$ representing an $F$-basis of $H^1_{\dR}(U/F)$. Put
\begin{equation}\label{path}
 M=\begin{pmatrix}1&0\\a&L\end{pmatrix},\qquad
 a_i=\int_\delta\eta_i,\qquad L_{ij}=\int_{\beta_j}\eta_i.
\end{equation}
Rows record the constant function and the integrals of the chosen forms. Columns record the reference path and differences of paths.

More precisely, the set of paths modulo the commutator subgroup of the based fundamental group is a torsor under $H_1(U(\C),\Z)$. The reference path identifies its elements with columns $(1,v)^\tr$, where $v$ records the change of homology class. The same construction using the geometric \'etale path torsor and its abelian pro-$\ell$ quotient identifies the module of differences with $H_1(U(\C),\Z)\otimes\Z_\ell$ by comparison. Since the endpoints are rational, $G_F=\Gal(\overline F/F)$ acts affinely. In homogeneous coordinates write
\begin{equation}\label{action}
 \rho_\ell(\sigma)=\begin{pmatrix}1&0\\ w_\sigma&S_\sigma\end{pmatrix}.
\end{equation}
Thus $S_\sigma$ acts on differences and $w_\sigma$ measures the displacement of $\delta$. On every finite \'etale cover, the transported path acts on the fibers by conjugating the original transport by $\sigma$. This convention fixes the sign of $w_\sigma$.

\setcounter{hypothesis}{2}
\begin{hypothesis}[Curve paths]\label{hypC}
For the data above, let $f$ be a polynomial over $F$ in the entries of a $(d+1)$-square matrix. For every prime $\ell$, every unital embedding $\iota:\Z_\ell\hookrightarrow\C$ and every $\sigma\in G_F$,
\[
       f(M)=0 \quad\Longrightarrow\quad
       f\bigl(M\,\iota(\rho_\ell(\sigma))\bigr)=0 .
\]
\end{hypothesis}

The embedding is abstract. It exists by embedding a transcendence basis of $\Q_\ell/\Q$ into one of $\C/\Q$ and extending algebraically. We will arrange that the entries relevant to the translation are ordinary integers before applying $\iota$. The assertion is invariant under rational changes of the column basis, since $M$ changes to $MR$ and $\rho_\ell$ to $R^{-1}\rho_\ell R$. Changing a representative $\eta_i$ by an exact form changes $a_i$ by a scalar in $F$, which is an elementary row operation using the first row.

\begin{lemma}\label{cut}
Let $B/K$ be an abelian variety of positive dimension $b$ and $Q\in B(K)$ a nonzero point. After a finite extension $F/K$ containing $i=\sqrt{-1}$, one can find data as above and a morphism $j:U\to B_F$ with $j(x)=0$, $j(y)=Q$ and
\[
       j_*:H_1(U(\C),\Q)\twoheadrightarrow H_1(B(\C),\Q).
\]
\end{lemma}
\begin{proof}
For $b=1$ take $C=B$. Otherwise work first over $\Aq$ and cut successively by sufficiently ample hypersurfaces through $0$ and $Q$ until a curve $C$ remains. At each stage the linear system separates first jets at the two prescribed points subject to vanishing there, and is base point free elsewhere. Bertini's theorem and connectedness of ample divisors give a smooth connected section. Weak Lefschetz at each step gives surjectivity on rational first homology. When $\Z Q$ is Zariski dense one can also see surjectivity from the induced map $J(C)\to B$, whose image contains $Q$.

Choose a reduced divisor $D$ on $C$ of large degree containing $0,Q$. Divide its defining section of $\mathcal O_C(D)$ by a section nonvanishing on its support. The resulting finite map to $\mathbb P^1$ is unramified over zero. Delete the branch values and infinity and take the inverse image $U$ of the remaining open set. Both marked points survive. Loops on $C$ can be moved off the finitely many deleted points, which proves the assertion about $j_*$. All the data descend to a finite extension, which we enlarge to contain $i$.
\end{proof}

\section{Kummer translations and real closure}\label{sectop}

Suppose now that $Q\in B(K)\cap B(\R)^0$ and $\zar{\Z Q}=B$. Write
\[
 \Lambda=H_1(B(\C),\Z),\qquad \Lambda_+=H_1(B(\R)^0,\Z).
\]
Choose a $K$-basis of invariant differentials. In these Lie algebra coordinates let $\Pi$ denote the $b\times 2b$ period matrix on a fixed basis of $\Lambda$. We identify $\Lambda$ with $\Z^{2b}$. If $\gamma_1,\dots,\gamma_b$ form a basis of the real period lattice $\Lambda_+\subset\Lambda$, put
\[
   \Omega=(\Pi\gamma_1,\dots,\Pi\gamma_b),\qquad u=\Omega^{-1}z,
\]
where $z$ is any real logarithm of $Q$. The real exponential identifies $B(\R)^0$ with $\R^b/\Omega\Z^b$, so $\Omega$ is invertible and $u$ is well defined modulo $\Z^b$.

Use Lemma~\ref{cut} and let $D$ be the $2b\times d$ integral matrix of $j_*$ on homology. We take the first $b$ forms in \eqref{path} to be the pullbacks of the chosen invariant forms. Their classes are independent by the surjectivity of $j_*$ and de Rham comparison. The corresponding rows of $M$ are
\begin{equation}\label{block}
                 (a_B,\Pi D),\qquad a_B=z+\Pi c,\quad c\in\Z^{2b}.
\end{equation}
Indeed $j\delta$ and the real path defining $z$ differ by a cycle. No real path between the marked points on $U$ is needed.

\begin{lemma}[Prescribed translations]\label{kummer}
For all sufficiently large primes $\ell$ and every $v\in\Lambda$, there is a $\sigma\in G_F$ fixing $B[\ell^\infty]$ pointwise with
\[
                DS_\sigma=D,\qquad Dw_\sigma=v
                \quad\text{over }\Z_\ell .
\]
\end{lemma}
\begin{proof}
Lift $j\delta$ through multiplication by $\ell^n$, starting at zero. Its endpoint $R_n$ satisfies $[\ell^n]R_n=Q$ and $[\ell]R_{n+1}=R_n$. Identify $\Lambda/\ell^n\Lambda$ with $B[\ell^n]$ via $\lambda\mapsto\Pi\lambda/\ell^n\bmod\Pi\Lambda$. The endpoint of a path with column $(1,t)^\tr$ is then $R_n+Dt$ at level $n$. The rule extends to the completed paths by continuity on this finite fiber.

Apply the transport convention of \eqref{action} to the pullback of $[\ell^n]$ to $U$. For $\sigma$ fixing all the $\ell$-power torsion, it gives
\[
 R_n+Dw_\sigma+DS_\sigma t=\sigma R_n+Dt .
\]
First take $t=0$ and then subtract this identity from the identity for each basis vector $t$. Passing to the limit gives $DS_\sigma=D$ and identifies $Dw_\sigma$ with $(\sigma R_n-R_n)_n$.

The point $Q$ is non-degenerate in the terminology of Corvaja, Demeio, Javanpeykar, Lombardo and Zannier \cite{Kum}, since its cyclic subgroup is Zariski dense. By their Corollary~6.11, applied over $F$ with one sufficiently large prime, the map
\[
    \Gal(\overline F/F(B[\ell^\infty]))\longrightarrow T_\ell B,\quad
         \sigma\longmapsto(\sigma R_n-R_n)_n
\]
is surjective. Choose its value equal to the image of $v$ in $\Lambda\otimes\Z_\ell$.
\end{proof}

Let $K_B$ be the field generated over $\Aq$ by the pairings of a full algebraic de Rham basis of $H^1(B)$ with an integral homology basis.

\begin{theorem}[Normalized logarithms]\label{log}
Under Hypothesis~\ref{hypC}, $\trdeg_{K_B} K_B(u_1,\ldots,u_b)=b$.
\end{theorem}
\begin{proof}
Choose a rational right inverse $J$ of $D$. The loop columns in \eqref{block} recover $\Pi$ by multiplication by $J$. More generally, for a de Rham class $\xi$ on $B$ with period row $p_\xi$, write $j^*\xi=\sum_i d_i[\eta_i]$. Then $p_\xi D=(d_i)_i L$ with $(d_i)_i$ a row. This recovers every pure period from loop columns and algebraic coefficients.

Suppose a nonzero $f\in K_B[T_1,\ldots,T_b]$ satisfies $f(u)=0$. Enlarge $F$ to include the finitely many algebraic coefficients needed for the chosen expressions for all periods and for $f$. Use the base-changed curve and then choose $\ell$ as in Lemma~\ref{kummer}. Substituting $u=\Omega^{-1}(a_B-\Pi c)$ and clearing denominators gives a polynomial relation over $F$ on $M$. The denominators are nonzero and involve only pure periods and algebraic numbers.

Write $\widetilde w=\iota(w_\sigma)$ and $\widetilde S=\iota(S_\sigma)$. For any $v\in\Lambda$, the action in Hypothesis~\ref{hypC} transforms the designated rows by
\[
   (a_B,\Pi D)
     \begin{pmatrix}1&0\\\widetilde w&\widetilde S\end{pmatrix}
          =(a_B+\Pi v,\Pi D).
\]
The identity $p_\xi D\widetilde S=p_\xi D$ fixes the other recovered pure periods as well. In particular, all denominators remain unchanged. Taking $v=\sum_j n_j\gamma_j$ gives $f(u+n)=0$ for each $n\in\Z^b$. A translate of the integer lattice is Zariski dense in $\C^b$, as follows by induction from the univariate root bound. This contradicts the choice of $f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{density}]
For the point $Q$ above, Theorem~\ref{log} implies $h^\tr u\notin\Q$ for each $0\ne h\in\Z^b$. In fact, for density the preceding argument only needs to preserve the polynomial of degree at most $b$ obtained from
\[
             h^\tr\adj(\Omega)z-q\det\Omega=0,\qquad q\in\Q .
\]
Translation by $v=\gamma_j$ with $h_j\ne0$ would give the same equation with $z+\Omega e_j$ in place of $z$. Subtraction gives $h_j\det\Omega=0$, an impossibility. The Weyl criterion now gives equidistribution of $nQ$ in $B(\R)^0$ since the normalized geometric sums at every nonzero frequency tend to zero.

For any non-torsion $P\in A(K)$ let $B_P=(\zar{\Z P})^0$. Multiplying by a positive integer $m$ kills the finite algebraic component group, and a further factor kills the real component group of $B_P$. Thus $mP\in B_P(\R)^0$. As $[m]B_P=B_P$, we have $\zar{\Z mP}=B_P$. It follows that $\cl{\Z P}$ contains $B_P(\R)^0$. This inclusion is automatic for torsion points.

By Mordell--Weil, $\Gamma$ has finitely many generators $P_i$. Then $B=\sum_i B_{P_i}$, since the image of every generator modulo that sum is torsion and each summand is contained in $B$. Addition is surjective on real Lie algebras and hence on real identity components. Consequently $B(\R)^0\subseteq\cl{\Gamma}$. The group of real points of $\zar{\Gamma}$ modulo $B(\R)^0$ is finite, so the image of $\Gamma$ therein is closed. This proves both equalities. In the simple case, $B_P$ is a positive-dimensional $K$-subvariety for every non-torsion $P$, hence equals $A$.
\end{proof}

\section{The linear constraints on a tuple of points}\label{secmat}

Assume henceforth that $\Gamma$ is Zariski dense of rank $r>0$. Choose lifts $P_1,\ldots,P_r$ of a basis modulo torsion. The key distinction is between the subgroup of $A$ that they generate and the cyclic subgroup of $A^r$ generated by the tuple. Put
\[
 \mathbf P=(P_1,\ldots,P_r),\qquad B=(\zar{\Z\mathbf P})^0\subseteq A^r .
\]
Choose $m$ so that $\mathbf Q=m\mathbf P\in B(\R)^0$ generates a Zariski-dense subgroup of $B$. Write $Q_j=mP_j$. Fix period coordinates $A(\R)^0\simeq\T^g=\R^g/\Z^g$. Take a real normalized logarithm $u$ of $\mathbf Q$ in $B$ and push it forward by the inclusion $B\hookrightarrow A^r$. Arrange its image in a $g\times r$ matrix $X$ with columns $x_j$ representing $Q_j$. In these coordinates, putting $b=\dim B$, we have
\begin{equation}\label{generic}
 \M=H_1(B(\R)^0,\Q)\subseteq\operatorname{Mat}_{g\times r}(\Q),
 \qquad X=\sum_{i=1}^b u_i M_i ,
\end{equation}
where the $M_i$ are the images of the chosen integral basis. In particular, under Hypothesis~\ref{hypC}, any rational polynomial vanishing at $X$ vanishes identically on $\M$, by Theorem~\ref{log}. Independent generators modulo torsion need not give $gr$ independent coordinates. For example, one generator can be an endomorphism applied to another.

For $q\in\Q^r$, clear denominators and use the resulting integral coefficients in the sum map $A^r\to A$. Its image on $B$ is an abelian subvariety $B_q$ independent of the chosen denominator. This is the identity component of the Zariski closure of the cyclic group of the corresponding sum of points. A surjective map of abelian varieties induces a surjection on real Lie algebras and on rational homology of the real identity components. Thus
\begin{equation}\label{eval}
                   \M q=H_1(B_q(\R)^0,\Q).
\end{equation}

\begin{lemma}\label{expansion}
For a nonzero rational subspace $W\subseteq\Q^g$ set
\[
 V_W=\operatorname{span}_{\Q}\{Y^\tr w:Y\in\M,\ w\in W\}\subseteq\Q^r.
\]
Then $\dim V_W\ge\rho_\Gamma\dim W$. If $A$ is simple, then $\M q=\Q^g$ and $\M^\tr w=\Q^r$ for all nonzero $q\in\Q^r$, $w\in\Q^g$.
\end{lemma}
\begin{proof}
Let $D$ be the sum of all $B_q$ for $q\in V_W^\perp$. A finite subsum of maximal dimension gives this sum. By \eqref{eval}, $H_1(D(\R)^0,\Q)$ is contained in $W^\perp$, so $\dim(A/D)\ge\dim W$. Moreover $B_q\subseteq D$ if and only if $q\in V_W^\perp$. This is equivalent to the corresponding sum being torsion modulo $D$. The map $\Q^r\to(A/D)(K)\otimes\Q$ defined by the generators therefore has kernel $V_W^\perp$. It follows that
\[
 \dim V_W=\rank\pi_D(\Gamma)\ge\rho_\Gamma\dim(A/D).
\]
If $A$ is simple, every nonzero rational combination is non-torsion after clearing denominators, so $B_q=A$. A nonzero $q$ orthogonal to $\M^\tr w$ would now force $w$ to annihilate $\Q^g$.
\end{proof}

\begin{lemma}[Rank on rational subspaces]\label{rank}
Assume Hypothesis~\ref{hypC}. Let $T\subseteq\Q^g\oplus\Q^r$ have dimension $d$, and set
\[
       L_Y(h,k)=Y^\tr h-k,\qquad s=\rank_\R(L_X|_{T_\R}).
\]
Then $s\ge\rho_\Gamma(d-s)$. For simple $A$ we have $s=\min(d,r)$, and the restriction of $(q,p)\mapsto Xq-p$ to any rational $d$-plane in $\Q^r\oplus\Q^g$ has rank $\min(d,g)$.
\end{lemma}
\begin{proof}
By \eqref{generic}, $s$ is the maximum rank on $\M$ and is attained at a rational $Y_0\in\M$. Indeed a minor nonzero at $X$ is nonzero somewhere on the rational parameter space, and larger minors vanish identically. Suppose $s<d$. Projection of the kernel of $L_{Y_0}|_T$ onto the $h$-factor is injective. Denote its image by $W$, of dimension $d-s$.

For any $Y\in\M$, the perturbation $L_{Y_0+tY}|_T$ has rank at most $s$ for all rational $t$. In bases reducing the constant map to an identity block of size $s$ and zeros elsewhere, border this block by one row and one column. The linear coefficient of each resulting minor is the corresponding entry of the perturbation from kernel to cokernel. It vanishes. Thus $V_W\subseteq\im(L_{Y_0}|_T)$. Lemma~\ref{expansion} gives the inequality, and forces $s=r$ when $A$ is simple. The case $s=d$ is immediate. Interchanging the roles of the two factors and using $\M q=\Q^g$ gives the last assertion.
\end{proof}

\section{The uniform covering exponent}\label{secapprox}

Let $\F$ be the field over $\Aq$ generated by ordinary integrals of regular algebraic one-forms on smooth affine curves over $\Aq$, taken along piecewise $C^1$ paths between algebraic points. Loops based at algebraic points are included. This smaller field suffices even though the source in Appendix~\ref{app} allows iterated integrals. Equations \eqref{path} and \eqref{block}, together with a rational right inverse of $D$, show that every entry of $X$ belongs to $\F$. The same conclusion holds for the normalized real logarithm of any real algebraic point of $A(\R)^0$. Indeed, Lemma~\ref{cut} applies without any density assumption, and the origin needs no construction.

\setcounter{hypothesis}{18}
\begin{hypothesis}[Subspace theorem for curve periods]\label{hypS}
Let $d\ge2$, and let $L_1,\ldots,L_d$ be complex linearly independent linear forms in $d$ variables with coefficients in $\F$. For every $\eps>0$, the nonzero vectors $v\in\Z^d$ satisfying
\[
              \prod_{i=1}^d |L_i(v)|\le\norm{v}_\infty^{-\eps}
\]
lie in a finite union of proper rational linear subspaces.
\end{hypothesis}

We use the following consequence repeatedly. Given an infinite set of distinct integer vectors, choose a rational subspace $T$ of least dimension $d$ containing infinitely many of them. No $d$ independent forms on $T$ with coefficients in $\F$ can have product $O(\norm{v}_\infty^{-\eps})$ along an infinite subset in $T$. In a lattice basis of $T\cap\Z^n$ the norms are comparable and a smaller $\eps$ absorbs the constant. Hypothesis~\ref{hypS} would then contradict minimality. In dimension one the conclusion follows directly from linear growth.

Write $\norm z_{\T^j}=\min_{p\in\Z^j}\norm{z-p}_\infty$ and $\rho=\rho_\Gamma$.

\begin{proposition}\label{dual}
Under Hypotheses~\ref{hypC} and~\ref{hypS}, for every $\eps>0$,
\begin{equation}\label{dioph}
    \norm{X^\tr h}_{\T^r}\gg_\eps\norm h_\infty^{-1/\rho-\eps}
    \qquad(0\ne h\in\Z^g).
\end{equation}
\end{proposition}
\begin{proof}
The left side is positive since the $Q_j$ generate a finite-index subgroup of $\Gamma$ contained in $A(\R)^0$ and dense there by Theorem~\ref{density}. Suppose infinitely many $h$ give a value smaller than the right-hand power with constant one. Choose nearest integers $k$ and a minimal $T$ for the pairs $(h,k)$ as above. We have $\norm{(h,k)}_\infty\asymp\norm h_\infty$. Select $s$ independent error forms from $L_X|_T$ and complete them by $d-s$ coordinate forms. Their product in absolute value is
\[
       O\bigl(\norm h_\infty^{\,d-s-s/\rho-s\eps}\bigr).
\]
The exponent is negative by Lemma~\ref{rank}, a contradiction. The finitely many exceptions are absorbed in the constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cover}]
Fix $0<\delta<\rho$ and put $a=N^{-\rho+\delta}$. Consider the full lattice
\[
  \mathcal L_N=\{(a^{-1}(Xq-p),N^{-1}q):p\in\Z^g,\ q\in\Z^r\}.
\]
Its dual consists of $(ah,N(k-X^\tr h))$ for $h\in\Z^g$, $k\in\Z^r$. We claim that the shortest nonzero dual length tends to infinity. A nonzero vector of bounded length would have $h\ne0$ for large $N$ and $\norm h_\infty\ll N^{\rho-\delta}$. Its second block would then have length at least a constant times
\[
                 N^{1-(\rho-\delta)(1/\rho+\eps)}
\]
by \eqref{dioph}. Taking $\eps$ sufficiently small gives a contradiction.

The Euclidean transference inequality $\mu(\mathcal L_N)\lambda_1(\mathcal L_N^*)\ll_{g+r}1$ for covering radius and shortest dual length \cite{Ban} gives $\mu(\mathcal L_N)<1$ eventually. Approximating $(a^{-1}x,0)$ for any lift $x$ of a torus point yields $\norm q_\infty\le N$ and $\norm{Xq-x}_{\T^g}\le a$. Since the $Q_j$ are independent modulo torsion, $\hh(\sum q_jQ_j)\asymp\norm q_\infty^2$. Taking $N$ a sufficiently small fixed multiple of $\sqrt H$ and allowing $\delta$ to tend to zero proves the upper bound.

For the reverse inequality choose $D$ attaining \eqref{rho} and put $e=\dim(A/D)$, $s=\rank\pi_D(\Gamma)$. Height at most $H$ bounds all free coordinates in the original generators by $O(\sqrt H)$. Their images in a basis modulo torsion of $\pi_D(\Gamma)$ have the same bound. Thus at most $O(H^{s/2})$ distinct points occur in the quotient. Projection is Lipschitz and maps the real identity component onto the corresponding component of $A/D$. Comparing the volume of that component with the total volume of the projected covering balls gives
$1\ll H^{s/2}\eta_\Gamma(H)^e$. This proves the lower bound.
\end{proof}

\section{Discrepancy and individual targets}\label{secextra}

Throughout this section $A$ is simple and Hypotheses~\ref{hypC} and~\ref{hypS} are assumed. The rank statements of Lemma~\ref{rank} allow the several approximation errors to be used simultaneously.

\subsection{A multiplicative estimate}

For $0\ne h\in\Z^g$ define $R(h)=\prod_{i=1}^g\max(1,|h_i|)$ and $t_j(h)=\norm{h^\tr x_j}_{\T}$. Each $t_j(h)$ is positive by the cyclic case of Theorem~\ref{density}.

\begin{lemma}\label{mult}
For every $\eps>0$ one has
\[
             R(h)\prod_{j=1}^r t_j(h)\gg_\eps\norm h_\infty^{-\eps}.
\]
\end{lemma}
\begin{proof}
Suppose infinitely many $h$ violate the inequality with constant one. As in Proposition~\ref{dual} take $k$ nearest to $X^\tr h$ and choose a minimal rational $T$ containing infinitely many pairs $(h,k)$. Let $d=\dim T$. If $d\ge r$, the $r$ error forms are independent on $T$ by Lemma~\ref{rank}. Complete them by $d-r$ of the $h$-coordinates, possible because $(h,k)\mapsto (h,L_X(h,k))$ is invertible. The product is at most $R(h)\prod_j t_j(h)$.

If $d<r$, pass to an infinite subset on which one fixed error is smallest. It is at most $\norm h_\infty^{-\eps/r}$ in absolute value and does not vanish identically on $T$. The error forms have rank $d$, so we may complete this one to a basis using only other errors, all bounded by one. In either case we contradict the minimal-subspace consequence of Hypothesis~\ref{hypS}.
\end{proof}

\subsection{Sampling over rectangles}

For positive integers $N_1,\ldots,N_r$ set $N=\prod_j N_j$. Consider the $N$ points $Xq\bmod\Z^g$ with $0\le q_j<N_j$. Write $\mathcal D_N$ for the supremum, over half-open axis-parallel boxes in $[0,1)^g$, of the absolute difference between sample proportion and volume.

\begin{theorem}\label{disp}
Uniformly in the side lengths, $\mathcal D_N\ll_\eps N^{-1+\eps}$ for every $\eps>0$.
\end{theorem}
\begin{proof}
The Erd\H os--Tur\'an--Koksma inequality \cite{DT} and the geometric sum in each parameter give, for $H\ge2$,
\begin{equation}\label{etk}
 \mathcal D_N\ll_g H^{-1}
    +\frac1N\sum_{0<\norm h_\infty\le H}
          \frac{1}{R(h)\prod_j t_j(h)} .
\end{equation}
Partition the frequencies dyadically according to $\max(1,|h_i|)\asymp A_i$ and $t_j(h)\asymp B_j$. Write $V=\prod_i A_i\prod_j B_j$. For each nonempty block, Lemma~\ref{mult} gives $V\gg_\eps H^{-\eps}$ and $B_j\gg_\eps H^{-g-\eps}$ for every $j$. There are $O_\eps((\log H)^{g+r})$ blocks.

For each frequency take the signed errors $e_j(h)=h^\tr x_j-k_j$. Divide the $j$th coordinate by $B_j$ to place these vectors in a fixed bounded box. If two scaled vectors have sup distance $s$, then $t_j(h-h')\le sB_j$ for every $j$. Since $R(h-h')\ll_g\prod_i A_i$, Lemma~\ref{mult} with $h-h'$ gives $s^rV\gg_\eps H^{-\eps}$. Packing disjoint small cubes around the scaled vectors bounds their number by $O_\eps(1+VH^\eps)=O_\eps(VH^\eps)$. Each block therefore contributes $O_\eps(H^\eps)$ to the sum. Take $H=N$ for $N\ge2$ and decrease $\eps$ to absorb the logarithms.
\end{proof}

Arbitrarily small boxes around a sample show $\mathcal D_N\ge1/N$. For $r=1$, the largest empty cube and the volume bound give covering radius $N^{-1/g+o(1)}$ for the first $N$ multiples of $Q_1$. The argument supplies no effective threshold.

\subsection{Fixed targets}

For $S\in A(\R)^0$ let
\[
 \sigma_\Gamma(S)=
 \limsup_{\substack{\gamma\in\Gamma\\\hh(\gamma)\to\infty}}
                 \frac{-\log\dist(S,\gamma)}{\log\hh(\gamma)} .
\]

\begin{theorem}\label{target}
One has $\sigma_\Gamma(S)\ge r/(2g)$ for every $S$. Equality holds for Haar-almost every $S$ and for every $S$ whose normalized coordinates belong to $\F$, in particular every real algebraic point in $A(\R)^0$.
\end{theorem}
\begin{proof}
For $S\notin\Gamma$, the approximants in Theorem~\ref{cover} necessarily have heights tending to infinity, since bounded height gives only finitely many points. This proves the lower bound. If $S\in\Gamma$, place the $(N+1)^r$ distinct points $Xq$ with $0\le q_j\le N$ into fewer than $(N+1)^r$ equal boxes of side $O(N^{-r/g})$. A nonzero difference tends to zero with height $O(N^2)$. Translating by $S$ gives the same bound on the exponent. For $\kappa>r/(2g)$ the total volume of balls of radius $H^{-\kappa}$ about points of height in $[H,2H)$ is $O(H^{r/2-g\kappa})$. Summing over dyadic $H$ and using Borel--Cantelli proves the almost-everywhere assertion.

Now let the target have coordinates in $\F$. Only the identity component matters for arbitrarily close approximation. The subgroup generated by the $Q_j$ has finite index in $\Gamma\cap A(\R)^0$. Every coset representative has coordinates in $\F$ since some positive multiple is in that subgroup. Subtract a representative and denote the resulting target coordinates by $y\in\F^g\cap\R^g$.

If the asserted upper bound fails, for some coset and some $\eps>0$ there are infinitely many distinct pairs $(q,p)$ with
\[
               \norm{Xq-p-y}_\infty<\norm q_\infty^{-r/g-\eps}.
\]
Here we used the equivalence of height with $\norm q_\infty^2$ for large $q$ in the coset. Choose a minimal rational subspace $T$ containing infinitely many $(q,p,1)$ and put $D=\dim T-1$. The slice $T\cap\{t=0\}$ has dimension $1\le D\le r+g$. On this slice the error map $Xq-p-ty$ has rank $s=\min(D,g)$ by Lemma~\ref{rank}. Select $s$ independent errors there, complete by $D-s$ coordinates, and add the form $t$ on $T$. These forms are independent on $T$ and the absolute product at the indicated vectors is
\[
               O\bigl(\norm q_\infty^{D-s-(r/g+\eps)s}\bigr).
\]
The exponent is negative in both cases $D\le g$ and $D>g$. Since $\norm{(q,p,1)}_\infty\asymp\norm q_\infty$, this contradicts minimality.
\end{proof}

Taking $\Gamma=A(K)$ of positive rank and the infimum over targets outside $A(K)$ yields the prediction of \cite[Conjecture~1.6]{FLMS}.

\section{Unconditional cases and examples}\label{secclassical}

The arguments in this section use neither Hypothesis~\ref{hypC} nor Hypothesis~\ref{hypS}.

\begin{proposition}\label{realpower}
Suppose that over a finite extension $L/K$ contained in $\R$ there is an isogeny $A_L\to E^g$ for an elliptic curve $E/L$. If $Q\in A(\R)^0$ generates a Zariski-dense cyclic subgroup, then $\cl{\Z Q}=A(\R)^0$.
\end{proposition}
\begin{proof}
The isogeny maps real identity components onto one another with finite kernel. If the image orbit were not dense, some nonzero integer character of the product of circles would vanish on it. In the same circle coordinate on every factor, this character is the sum map with those integer coefficients followed by the circle identification. The original orbit would lie in the kernel of a nonzero algebraic homomorphism $A_L\to E$. This contradicts Zariski density. Its real closure therefore has dimension $g$ and equals the connected torus $A(\R)^0$.
\end{proof}

\begin{proposition}\label{scalar}
In algebraic differential coordinates suppose the real period matrix is $\Omega=\omega D_0$ with $\omega\in\C^\times$ and $D_0\in\mathrm{GL}_g(\Aq)$. Let $Q\in A(\Aq)\cap A(\R)^0$ have Zariski-dense cyclic subgroup. For its normalized logarithm $u$, the numbers $1,u_1,\ldots,u_g$ are linearly independent over $\Aq$.
\end{proposition}
\begin{proof}
If $a^\tr u=c$ with $a\in\Aq^g\setminus\{0\}$ and $c\in\Aq$, put $\lambda=\Omega e_1$ and $z=\Omega u$. The vector $(z,\lambda)$ lies in the algebraic hyperplane
\[
         a^\tr D_0^{-1}X-c\,e_1^\tr D_0^{-1}Y=0
\]
and has exponential $(Q,0)$. The analytic subgroup theorem in the form of \cite[Theorem~6.2]{HW} provides an algebraic subgroup of $A^2$ whose Lie algebra contains the vector and is contained in that hyperplane. The subgroup contains $A\times 0$ by Zariski density, which forces $a=0$.
\end{proof}

The criterion holds in Proposition~\ref{realpower} because the isogeny maps the real period lattice to a finite-index sublattice of a product of identical rank-one lattices and has algebraic differential. It also holds if $A_{\Aq}$ is isogenous to a power of a CM elliptic curve. Indeed the rational period space of the latter curve is one-dimensional over its imaginary quadratic endomorphism field. Thus all of its periods are algebraic multiples of one period, and the differential of the isogeny transports this property.

\subsection{Trace kernels in all dimensions}

Let $E/\Q$ have no complex multiplication and let $L$ be a totally real degree-$n$ field, $n\ge2$. Form
\[
 A=\ker\bigl(\operatorname{Tr}:\operatorname{Res}_{L/\Q} E_L\longrightarrow E\bigr).
\]
Over the normal closure this is the sum-zero subgroup in $E^n$, isomorphic to $E^{n-1}$. If the sum-zero subspace of the rational permutation representation on the embeddings of $L$ is irreducible, then $A$ is simple over $\Q$. Indeed, $\Hom_{\Aq}(E,A)\otimes\Q$ is precisely that representation, and every positive-dimensional proper abelian subvariety defined over $\Q$ would give a nonzero proper invariant subspace by complete reducibility. Proposition~\ref{realpower} applies over the totally real normal closure after taking a multiple in the identity component.

\begin{proposition}
For every $g\ge1$ there is a $\Q$-simple trace kernel of dimension $g$ with a non-torsion rational point. Every non-torsion rational point on it satisfies the strong density conclusion.
\end{proposition}
\begin{proof}
Take $n=g+1$. Over the open set of reduced divisors in the complete linear system $|n[0]|\simeq\mathbb P^{n-1}$ consider the cover ordering the support. It has degree $n!$. Its total space parametrizes distinct $R_1,\ldots,R_n$ with sum zero and is a nonempty open subset of $E^{n-1}$, hence geometrically integral. Choosing $n-1$ general real points and adjoining the negative of their sum gives a divisor with $n$ distinct real points. This property persists in a real open neighborhood.

Hilbert irreducibility with weak approximation \cite[Chapter~3]{Serre} gives a rational divisor in this neighborhood with integral ordered fiber. We may avoid all torsion points of degree at most $n$, a finite set by Northcott's theorem, since divisors through any one such point form a proper closed subset. Transitivity on the $n!$ orderings forces the Galois group on the support to be $S_n$. A support point generates a totally real field of degree $n$, has trace zero and is non-torsion. The sum-zero representation is irreducible over $\Q$, since subtracting a transposition of a nonconstant vector produces a nonzero multiple of some $e_i-e_j$, whose translates span the representation. The preceding argument finishes the proof.
\end{proof}

\begin{example}[A simple surface over $\Q$]
Take $E:y^2=x^3-3x+5$ and $L=\Q(\theta)$ with $\theta^3-3\theta+1=0$. The cubic is irreducible with discriminant $81$, so $L$ is totally real cyclic of degree three. A generator acts on the sum-zero representation with characteristic polynomial $T^2+T+1$. Also $j(E)=-2304/7$ is not integral, excluding complex multiplication. The three conjugates of $P=(\theta,2)$ lie on $y=2$, so $P$ has trace zero.

The discriminant of this model is $-9072$. At three split primes of good reduction, direct enumeration gives
\[
\begin{array}{c|ccc}
p&17&19&37\\ \hline
\text{roots of the cubic modulo }p&7,13,14&3,7,9&5,9,23\\
\#E(\mathbb F_p)&12&28&33
\end{array}
\]
The last row is $p+1+\sum_{x\bmod p}(\frac{x^3-3x+5}{p})$. If $P$ were torsion, a prime divisor $\ell$ of its order would divide every displayed count with $p\ne\ell$, by prime-to-$p$ injectivity of reduction. No such prime exists. Since $E(\R)$ is connected, so is $A(\R)\simeq E(\R)^2$. The multiples of this point are dense in the whole real surface.
\end{example}

\appendix
\section{Provenance of the two hypotheses}\label{app}

We give the comparison with a fixed revision of \cite{OA} to make the external mathematical inputs precise. The links refer to files in \texttt{lean/OAI/NumberTheory/Transcendence/}. The two main theorems use the hypotheses stated in Sections~\ref{secpaths} and~\ref{secapprox}. The source comparison does not certify the transitive dependencies of the formal proofs or formalize the geometric identifications used here.

\paragraph{Curve paths.}
The predicate \source{MixedTate/LoopD/Qual}{24}{LoopD.DQual} asserts stability of the polynomial relations of a comparison matrix under right multiplication by the image of a Galois matrix. The proof declaration is \source{Proofs/HoffmanBasis}{32}{LoopD.DQual.assembled}, with the passage to polynomials in \source{MixedTate/LoopD/Transfer}{244}{DQual.assemblyStep}. Two conditions on the comparison data occur in this statement.

First, the predicate \source{Curves/Integrals/Frame}{96}{CoverReady} concerns finite \'etale covers of punctured affine lines over a dense number field. The coordinate ring in Lemma~\ref{cut} is finite \'etale over $F[t,1/f(t)]$ for a nonzero polynomial $f$, as in the definition of \source{Curves/Cover/Defs}{120}{Cover}. The proof \source{Proofs/ZetaAndExponentials}{17}{CoverReadyQual.assembled} supplies the qualitative condition for \source{Curves/Integrals/Frame}{38}{PathFrame.vertex} at truncation order one. Second, \source{Curves/Paths/GalMatrix}{292}{PathBasis.continuous\_gal} supplies continuity for the integral Galois representation.

To see the matrix convention, take the constant and the one-letter coefficients of the path series. The \source{Curves/Paths/PathBasis}{284}{reference path and generators} have expansions $1$ and $1+X_j$, respectively. All products of two letters vanish at this order. Thus the linear coordinates of a path difference are its abelianization coordinates. By \source{Curves/Integrals/Comparison}{244}{compGL\_betti}, multiplication by the comparison matrix evaluates the corresponding integrals. Subtracting the reference column gives exactly the closed-loop columns of \eqref{path}. The compatibility of transport on finite \'etale fibers in \source{Curves/Paths/GalRel}{202}{GalRel} and the action on path coordinates in \source{Curves/Paths/GalMatrix}{278}{gal\_proBetti} give \eqref{action}. In particular one must use $M\rho$ for the transformed columns. The proof needs only $DS_\sigma=D$ on the projected loops. It places no such restriction on the full curve homology.

\paragraph{Subspace theorem.}
The field in \source{CurvePeriods/ApproximationAndSubspace}{22}{curvePeriodField} contains $\F$, since on an affine curve every regular differential is a finite sum of forms $f\,dg$. Taking the finite set of primes empty in \source{CurvePeriods/ApproximationAndSubspace}{186}{integer\_subspace} gives Hypothesis~\ref{hypS}. The general period orbit bound of \cite[Theorem~7.3]{Orbit} is a related statement with broader geometric scope. It is not invoked in the proofs above.

\section*{Disclosure}
OpenAI ChatGPT was used extensively in developing the arguments, identifying and comparing sources, checking the finite example and drafting the manuscript. The Lean declarations cited above were inspected at source level. Their dependencies were not independently rebuilt for this paper.

\end{document}